\documentclass[11pt,reqno,letterpaper]{amsart}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,tabularx,array,xurl,needspace,float}
\usepackage[section]{placeins}
\usepackage[table]{xcolor}
\usepackage{tikz,tikz-cd}
\usetikzlibrary{arrows.meta,positioning,calc,decorations.pathreplacing,fit}
\definecolor{Ink}{HTML}{20384A}
\definecolor{Teal}{HTML}{147D85}
\definecolor{Amber}{HTML}{926018}
\definecolor{Blue}{HTML}{285F91}
\definecolor{Purple}{HTML}{76528D}
\definecolor{Coral}{HTML}{B54640}
\definecolor{Pale}{HTML}{F0F5F6}
\usepackage[colorlinks=true,linkcolor=Blue,citecolor=Teal,urlcolor=Blue]{hyperref}
\hypersetup{pdfauthor={Eren Ercan},bookmarksnumbered=true,pdfstartview=FitH}
\setlist{itemsep=3pt,topsep=5pt,leftmargin=2.2em}
\allowdisplaybreaks[2]
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\N}{\mathbb N}
\newcommand{\E}{\mathbb E}
\newcommand{\cP}{\mathcal P}

\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\supp}{supp}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Law}{Law}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\hypersetup{pdftitle={Quadratic total variance and integer convolution powers on spheres}}
\title{Quadratic total variance and integer convolution powers on spheres}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{11 December 2026}
\begin{document}
\begin{abstract}
We classify natural exponential families generated by nonpoint laws whose
total variance has the form
$\tr V(m)=c+\beta\cdot m-\alpha|m|^2$, with $\alpha>0$.
The coefficient is necessarily $\alpha=1/N$ for a positive integer $N$,
and the generating probability law is the $N$-fold convolution of a unique
law supported on an explicitly determined sphere. The sphere law is arbitrary:
it may be discrete, continuous, singular or nonsymmetric. No full affine-span
assumption is needed. The original law is automatically compactly supported,
and an identity on any nonempty natural-parameter neighborhood suffices.

The Laplace transform of every non-point sphere-supported law has a simple
complex zero. Consequently its local and global J\o rgensen sets are exactly
the positive integers. The proof passes to an Esscher-tilt limit with a
complex zero at minimum distance from the real space. A Rouch\'e argument
and the elliptic equation force that zero to be simple, and a second
Rouch\'e argument transfers a simple zero to the original transform.

For nonconstant observations, a single quadratic regression of total sample
variance on the sample mean
gives the same classification under a finite second moment alone, with an
explicit discrete set of regression coefficients. We also obtain the exact
divisibility spectrum of every classified law and the corresponding result
for positive definite quadratic forms and ellipsoids. Finally, the affine-trace
laws that classify autonomous Bass martingales are precisely the limits
with full affine span, in second Wasserstein distance, of spherical
convolution powers whose orders tend to infinity. All trace coefficients
then converge automatically. For limits in a proper affine subspace,
the complete answer is every square-integrable infinitely divisible law,
including laws without exponential moments. We prove sufficiency by
lifting truncated L\'evy measures to spheres of increasing radius.
\end{abstract}
\maketitle

\section{Introduction}

For a random vector, the trace of its covariance matrix is the expected
squared distance from its mean. It records one scalar quantity from the
covariance matrix. We determine all natural exponential families for which
this scalar is an affine function of the mean minus a positive multiple of
the squared norm of the mean. The answer retains an arbitrary probability
measure on a sphere, together with an integer convolution order.

Let $P$ be a probability measure on $\R^d$ whose moment-generating function
is finite near zero. Write
\[
 M(\theta)=\int e^{\theta\cdot x}P(dx),\qquad K=\log M,
 \qquad m(\theta)=\nabla K(\theta),\qquad V(\theta)=D^2K(\theta).
\]
Thus $m(\theta)$ and $V(\theta)$ are the mean and covariance under the
Esscher tilt $P_\theta(dx)=e^{\theta\cdot x-K(\theta)}P(dx)$.
When $P$ has full affine span, one may regard $V$ as a function of $m$.
The statements below are expressed in natural parameters and therefore
also include laws supported in a proper affine subspace.

\begin{maintheorem}[Quadratic total variance]\label{thm:main}
Let $P$ be a probability law on $\R^d$ which is not a point mass, and suppose
its moment-generating function is finite near zero. If, on a neighborhood
of zero,
\begin{equation}\label{eq:maintrace}
 \tr D^2K(\theta)
 =c+\beta\cdot\nabla K(\theta)-\alpha|\nabla K(\theta)|^2,
 \qquad \alpha>0,
\end{equation}
then $\alpha=1/N$ for a positive integer $N$. There is a unique probability
measure $\nu$ such that
\begin{equation}\label{eq:classification}
 P=\nu^{*N},\qquad
 \supp\nu\subseteq
 \left\{x:\left|x-\frac\beta2\right|^2
       =\frac cN+\frac{|\beta|^2}{4}\right\}.
\end{equation}
The displayed radius is positive. Conversely every non-point probability
measure on this sphere has an $N$-fold convolution satisfying
\eqref{eq:maintrace}. In particular, $P$ is compactly supported and the
identity holds for every real natural parameter.
\end{maintheorem}

The theorem applies to a natural exponential family on an arbitrary
nonempty natural domain by choosing an interior probability tilt. It also
applies when the identity is initially known on any nonempty open parameter
patch. Analyticity propagates the identity within the natural domain, and
the conclusion makes that domain all of $\R^d$ for the probability tilt.

For a probability law with a moment-generating function near zero, define
its \emph{local J\o rgensen set} by
\begin{equation}\label{eq:localjorgensen}
 \Lambda_{\mathrm{loc}}(P)=
 \{t>0:M_P^t=M_Q\text{ near zero for some probability law }Q\}.
\end{equation}
When $M_P$ is finite on all of $\R^d$, the usual J\o rgensen set asks for
this equality on the whole natural domain \cite{Jorgensen}. Our result
identifies both sets.

\begin{maintheorem}[All convolution powers on a sphere]\label{thm:powers}
Let $\nu$ be a non-point probability law supported on a Euclidean sphere.
Its entire Laplace transform has a simple complex zero, and
\begin{equation}\label{eq:jorgensen}
 \Lambda_{\mathrm{loc}}(\nu)=\Lambda(\nu)=\{1,2,3,\ldots\}.
\end{equation}
Consequently, if $P=\nu^{*N}$ is as in Theorem~\ref{thm:main}, then
\begin{equation}\label{eq:rootspectrum}
 \Lambda_{\mathrm{loc}}(P)=\Lambda(P)
 =\left\{\frac jN:j=1,2,3,\ldots\right\}.
\end{equation}
Every admissible convolution power is unique. The largest integer $q$ for
which $P$ has an identical $q$-fold convolution root is $N$; the admissible
integer root orders are exactly the positive divisors of $N$.
\end{maintheorem}

For independent copies $Y_1,\ldots,Y_n$ of $Y\in L^2(\R^d)$, set
\begin{equation}\label{eq:samplestatistics}
 \overline Y_n=\frac1n\sum_{i=1}^nY_i,
 \qquad S_n^2=\frac1{n-1}\sum_{i=1}^n|Y_i-\overline Y_n|^2.
\end{equation}
The second statistic is the unbiased estimator of total variance.

\begin{maintheorem}[One conditional regression]\label{thm:regression}
Let $Y\in L^2(\R^d)$ be nonconstant. For one integer $n\ge2$, suppose
\begin{equation}\label{eq:regression}
 \E[S_n^2\mid\overline Y_n]
   =c_0+\beta_0\cdot\overline Y_n-a|\overline Y_n|^2,
 \qquad a>0.
\end{equation}
Then there is a positive integer $N$ such that
\begin{equation}\label{eq:regressiongrid}
 a=\frac n{nN-1}.
\end{equation}
The law of $Y$ is the $N$-fold convolution in
\eqref{eq:classification}, with
\begin{equation}\label{eq:coefficientconversion}
 c=\frac{c_0}{1+a/n},\qquad
 \beta=\frac{\beta_0}{1+a/n}.
\end{equation}
Conversely every such convolution satisfies a quadratic conditional
regression for every sample size $n\ge2$. Its coefficient of
$-|\overline Y_n|^2$ is exactly $n/(nN-1)$.
\end{maintheorem}

Theorem~\ref{thm:regression} assumes only a finite second moment.
Compact support and all exponential moments follow from the regression.
For $d=1$, a sphere contains two points, so the conclusion is an affine
binomial law. In higher dimension the spherical factor can carry arbitrary
angular information.

Here $\cP_2$ denotes probability laws with a finite second moment, and
$W_2$ denotes the second Wasserstein distance.

\begin{maintheorem}[Complete closure of spherical convolution powers]
\label{thm:completeclosure}
Fix an ambient dimension $d\ge1$. A law $P\in\cP_2(\R^d)$ is a
limit in second Wasserstein distance of laws $\nu_N^{*N}$, with
$\nu_N$ supported on a sphere, exactly in the following cases:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $P$ has full affine span, its moment-generating function is finite
near zero, and its total variance under Esscher tilting is affine in
the mean;
\item $P$ is supported in a proper affine subspace and is infinitely
divisible.
\end{enumerate}
Every law in \textup{(i)} is infinitely divisible and has the spectral
representation \eqref{eq:affineLK}. In \textup{(i)}, convergence of the
laws forces convergence of their trace coefficients. In both cases the
approximating laws can preserve the mean exactly for every $N$.
\end{maintheorem}

Thus one extra ambient coordinate allows spherical convolution powers
to approximate every square-integrable infinitely divisible law.
When the limiting law occupies the full ambient affine space, the
spectral sphere persists and gives precisely the affine-trace class
associated with autonomous Bass martingales.

\begin{table}[t]
\centering\small
\renewcommand{\arraystretch}{1.22}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{.25\textwidth}X@{}}
\toprule
Datum & Exact conclusion \\
\midrule
Concave quadratic total variance &
The coefficient is $1/N$, and the law is a unique $N$-fold spherical
convolution (Theorem~\ref{thm:main}). \\
One spherical factor &
Its Laplace transform has a simple complex zero; all admissible positive
powers are integers (Theorem~\ref{thm:powers}). \\
One sample-variance regression &
A second moment suffices; the regression coefficient is $n/(nN-1)$
(Theorem~\ref{thm:regression}). \\
Increasing convolution orders &
The $W_2$ limits have affine trace when their affine span is full;
every infinitely divisible law on a proper affine subspace occurs
(Theorem~\ref{thm:completeclosure}). \\
\bottomrule
\end{tabularx}
\caption{The same spherical factor determines the variance identity,
the admissible powers and the conditional regression. The last row
identifies the limit of the entire class.}
\label{tab:results}
\end{table}

\subsection{Relation to earlier work}

Tweedie~\cite{Tweedie} and Laha--Lukacs~\cite{LahaLukacs} characterized
scalar laws through quadratic regressions of sample statistics. Morris's
classification~\cite{Morris} expresses the scalar result through quadratic
variance functions. The negative quadratic case in dimension one is the
binomial family. The present result gives the trace analogue in every
dimension, with arbitrary spherical factors replacing two-point factors.

For a single law on the unit sphere, the identity
$\tr\Cov(X)=1-|\E X|^2$ follows directly from $|X|=1$.
Nonnenmacher and Sahani~\cite[Section~2.1]{NonnenmacherSahani} use this
identity for arbitrary sphere-supported laws and then impose rotational
symmetry to study the von Mises--Fisher family. Our classification starts
with a trace identity for an unspecified probability law and determines
both its spherical convolution factor and its integer convolution order.

The matrix regression studied by L\'opez Bl\'azquez and
Pommeret~\cite[Theorem~3.1 and Corollary~4.1]{LopezPommeret} specifies the
full conditional matrix and yields the simple quadratic families classified
by Casalis~\cite{Casalis}. Those hypotheses determine each covariance
entry. Equation~\eqref{eq:maintrace} determines their sum and permits
continuous nonsymmetric measures on a sphere. Their process formulation
\cite[Section~4.2]{LopezPommeret} assumes the relevant J\o rgensen set;
Theorem~\ref{thm:powers} determines it for every spherical factor.

Ben Arab, Masmoudi and Zribi~\cite{BenArab} studied identification by the
trace of the covariance in natural parameters. In the author's primary
thesis version~\cite[Theorems~1.3.5--1.3.6]{BenArabThesis}, the laws being
compared are infinitely divisible and additional initial moment or convex
support data are prescribed. Here the coefficient of $|m|^2$ is negative,
and the complete answer has a discrete divisibility spectrum. The proof
establishes this spectrum directly.

Our earlier work~\cite{ErcanVBCO,ErcanBass} studies convex-order
constructions and the affine trace relation associated with autonomous
Bass martingales. Theorem~\ref{thm:closure} below identifies that affine
class as a limit of the present negative quadratic class. The elliptic
representation used in both problems is the same positive harmonic
representation. The integer restriction here requires the complex-zero
argument of Section~\ref{sec:powers}.

\subsection{Proof organization}

Section~\ref{sec:compactness} proves compact support directly from a
conditional-moment identity. Section~\ref{sec:powers} proves the integer
power theorem. Section~\ref{sec:classification} combines it with a positive
elliptic representation to prove the classification. Section~\ref{sec:regression}
derives the statistical and ellipsoidal forms. Section~\ref{sec:closure}
establishes the limit relation with affine trace variance.

\section{Conditional moments force compact support}\label{sec:compactness}

The first step uses positivity of sample variance. It avoids any assumption
about the original natural parameter domain beyond a neighborhood on which
the stated identity holds.

\begin{lemma}[A local trace identity gives a conditional regression]
\label{lem:regressionidentity}
Suppose $P$ has a moment-generating function near zero and satisfies
\eqref{eq:maintrace}, with $\alpha>0$. For every integer $n\ge2$ with
$n>\alpha$,
\begin{equation}\label{eq:derivedregression}
 \E[S_n^2\mid\overline Y_n]
 =\frac{c+\beta\cdot\overline Y_n-\alpha|\overline Y_n|^2}
        {1-\alpha/n}.
\end{equation}
\end{lemma}

\begin{proof}
Tilt the joint sample by $e^{\theta\cdot\sum_iY_i}$, normalized by
$M(\theta)^n$. The variables remain independent with common law $P_\theta$.
If $m=\nabla K(\theta)$ and $V=D^2K(\theta)$, then
\[
 \E_\theta S_n^2=\tr V,
 \qquad \E_\theta\overline Y_n=m,
 \qquad \E_\theta|\overline Y_n|^2=|m|^2+\frac1n\tr V.
\]
It follows from \eqref{eq:maintrace} that
\[
 \E_\theta\!\left[
 (1-\alpha/n)S_n^2-c-\beta\cdot\overline Y_n
        +\alpha|\overline Y_n|^2\right]=0.
\]
Multiply by $M(\theta)^n$. This says that the signed measure obtained by
weighting the law of $\overline Y_n$ by the conditional expectation of
the bracketed expression has zero Laplace transform on an open
neighborhood. This signed measure has exponential moments on a smaller
neighborhood, because the sample law does and the weight is quadratic.
Uniqueness of Laplace transforms therefore makes it zero, which gives
\eqref{eq:derivedregression}.
\end{proof}

\begin{lemma}[Compact support]\label{lem:compact}
Under the hypotheses of Lemma~\ref{lem:regressionidentity},
\begin{equation}\label{eq:supportball}
 \supp P\subseteq
 \{x:c+\beta\cdot x-\alpha|x|^2\ge0\}.
\end{equation}
The same conclusion holds for a square-integrable law satisfying
\eqref{eq:regression}, with $(c,\beta,\alpha)$ replaced by
$(c_0,\beta_0,a)$.
\end{lemma}

\begin{proof}
Choose $n\ge2$ with $n>\alpha$ in the first case. The conditional
expectation in \eqref{eq:derivedregression} is nonnegative, so the law of
$\overline Y_n$ is supported in the closed set on the right of
\eqref{eq:supportball}. This set is a compact ball, possibly empty or a
single point, since $\alpha>0$.

If $x\in\supp P$, then each event
$\{Y_1,\ldots,Y_n\in B(x,\varepsilon)\}$ has positive probability. On
this event the sample mean belongs to $B(x,\varepsilon)$. Thus
$x\in\supp\Law(\overline Y_n)$, and \eqref{eq:supportball} follows.
For \eqref{eq:regression}, the same argument starts with its nonnegative
right side and requires no moment-generating function.
\end{proof}

In particular, a non-point law makes the ball have positive radius.
The compactness conclusion will also remove a possible analytic
continuation issue in the local convolution-power problem.

\section{The exact convolution powers of a spherical law}\label{sec:powers}

Let $\nu$ be supported on the sphere $\{|x|=R\}$, where $R>0$, and write
\begin{equation}\label{eq:sphericaltransform}
 h(z)=\int e^{z\cdot x}\nu(dx),\qquad z\in\C^d.
\end{equation}
The bilinear expression $z\cdot x$ has no complex conjugation. The
function is entire and satisfies
\begin{equation}\label{eq:helmholtz}
 \Delta h=R^2h,
 \qquad |h(z)|\le e^{R|\operatorname{Re}z|}.
\end{equation}
At a real parameter, the trace of the covariance of the tilted sphere law is
\begin{equation}\label{eq:spheretrace}
 \Delta\log h=R^2-|\nabla\log h|^2.
\end{equation}

\begin{lemma}[Local powers are entire]\label{lem:localentire}
Suppose that, for some $t>0$, $h^t$ agrees near zero with the
moment-generating function $M$ of a probability law. Then that law is
compactly supported, $M$ is entire, and $M=h^t$ at every real parameter.
\end{lemma}

\begin{proof}
Near zero, $K=\log M=t\log h$. Equation~\eqref{eq:spheretrace} gives
\[
 \Delta K=tR^2-\frac1t|\nabla K|^2.
\]
Lemma~\ref{lem:compact}, with $\alpha=1/t$, makes the law of $M$
compactly supported. Both $K$ and $\log h$ are then real analytic on
$\R^d$, so their local equality propagates along every real segment.
\end{proof}

The next lemma records the geometric step in the zero argument. The point
at which the minimum is attained may be a singular zero before the
conclusion is proved.

\begin{lemma}[A nearest zero is simple]\label{lem:nearestzero}
Let $F$ be a nonzero entire function on $\C^d$ satisfying
$\Delta F=R^2F$. Suppose $F(ib)=0$ for a nonzero real vector $b$, and
$F$ has no zeros in $\{z:|\operatorname{Im}z|<|b|\}$.
Then $F$ has a simple zero at $ib$.
\end{lemma}

\begin{proof}
Let $P$ be the first nonzero homogeneous Taylor term of $F$ at $ib$, and
let its degree be $m\ge1$. We first prove
\begin{equation}\label{eq:zerocone}
 \{v:P(v)=0\}\subseteq\{v:b\cdot v=0\}.
\end{equation}
Suppose instead that $P(v)=0$ and $b\cdot v\ne0$. Multiplying $v$ by
a complex scalar preserves the equation $P(v)=0$ and allows us to arrange
$b\cdot\operatorname{Im}v<0$. Choose $w$ with $P(w)\ne0$.
Then $s\mapsto P(v+sw)$ is a nonzero polynomial with a zero at $s=0$.
Choose $\eta>0$ sufficiently small that it has no zeros on $|s|=\eta$
and that
\[
 b\cdot\operatorname{Im}(v+sw)<0\qquad (|s|\le\eta).
\]
Uniformly on the circle $|s|=\eta$,
\[
 \varepsilon^{-m}F(ib+\varepsilon(v+sw))\longrightarrow P(v+sw)
 \qquad(\varepsilon\downarrow0).
\]
Rouch\'e's theorem gives a zero of $F$ at
$ib+\varepsilon(v+s_\varepsilon w)$, with $|s_\varepsilon|<\eta$.
Its imaginary part has squared norm
\[
 |b|^2+2\varepsilon b\cdot\operatorname{Im}(v+s_\varepsilon w)
       +O(\varepsilon^2)<|b|^2,
\]
which is impossible. This proves \eqref{eq:zerocone}.

Use linear complex coordinates in which $b\cdot v=v_1$. The polynomial
$P(1,v_2,\ldots,v_d)$ has no zeros. A nonconstant complex polynomial
in any number of variables has a zero, as follows by restricting it to a
generic affine line. Hence $P(1,v_2,\ldots,v_d)$ is constant.
Homogeneity gives $P(v)=c(b\cdot v)^m$ for some $c\ne0$.
If $m\ge2$, the lowest-degree term of $\Delta F=R^2F$ gives
$\Delta P=0$, whereas
\[
 \Delta P=c\,m(m-1)|b|^2(b\cdot v)^{m-2}\ne0.
\]
Therefore $m=1$.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
 \fill[Pale] (-4.3,-1.2) rectangle (4.3,1.2);
 \draw[Blue,dashed] (-4.3,1.2)--(4.3,1.2);
 \draw[Blue,dashed] (-4.3,-1.2)--(4.3,-1.2);
 \draw[->,Ink] (-4.5,0)--(4.6,0) node[right] {real direction};
 \draw[->,Ink] (0,-1.8)--(0,2.25) node[above] {imaginary normal};
 \fill[Coral] (0,1.2) circle (2.6pt);
 \node[above right,Coral] at (0.12,1.2) {$ib$, a nearest zero};
 \node[Blue,align=center] at (-2.55,.57) {zero-free tube\\$|\operatorname{Im}z|<r_*$};
 \draw[->,very thick,Teal] (.1,1.13)--(1.2,.48);
 \draw[Teal] (1.2,.48) circle (.19);
 \node[Teal,anchor=west,align=left] at (1.6,.66) {Rouch\'e perturbation\\would enter the tube};
 \node[Ink,align=center] at (0,-2.22)
 {$P(v)=c(b\cdot v)^m$ and $\Delta P=0$ force $m=1$.};
\end{tikzpicture}
\caption{The normal complex slice in Lemma~\ref{lem:nearestzero}.
The argument applies at a possibly singular zero. A tangent direction
outside $b\cdot v=0$ would create a zero inside the zero-free tube.
The elliptic equation then rules out multiplicity greater than one.}
\label{fig:nearestzero}
\end{figure}

\begin{lemma}[An Esscher limit attains the nearest-zero distance]
\label{lem:esscherzero}
If $\nu$ in \eqref{eq:sphericaltransform} is not a point mass, there
are real parameters $a_j$ and a sphere-supported probability law
$\nu_\infty$ such that
\[
 \frac{h(a_j+z)}{h(a_j)}\longrightarrow h_\infty(z)
       :=\int e^{z\cdot x}\nu_\infty(dx)
\]
locally uniformly on $\C^d$, and $h_\infty$ has a simple zero.
\end{lemma}

\begin{proof}
First, $h$ has a complex zero. Choose a real direction $e$ for which
$e\cdot X$ is nonconstant. The function $s\mapsto h(se)$ is entire of
exponential type. A zero-free entire function of exponential type is the
exponential of an affine function: an entire logarithm exists, the
Borel--Carath\'eodory inequality bounds it on disks by a linear function
of the disk radius, and the Cauchy estimates make every derivative of
order at least two vanish. Applied here this would give
$\Var(e\cdot X)=0$, a contradiction.

The distance of the zeros from the real space is positive. Indeed, for
$a,b\in\R^d$ with $|b|<\pi/(2R)$,
\[
 \operatorname{Re}\frac{h(a+ib)}{h(a)}
   =\int\cos(b\cdot x)\nu_a(dx)>0,
\]
where $\nu_a$ is the Esscher tilt. Define
\[
 r_*:=\inf\{|\operatorname{Im}z|:h(z)=0\}>0.
\]
Choose zeros $a_j+ib_j$ with $|b_j|\to r_*$. Pass to a subsequence
with $b_j\to b$, where $|b|=r_*$. Compactness of the sphere gives a
weakly convergent subsequence of the tilted laws $\nu_{a_j}$.
Their Laplace transforms converge locally uniformly on $\C^d$, because
all derivatives are uniformly bounded on each compact set. Denote the
limit by $h_\infty$; it satisfies $h_\infty(0)=1$,
$h_\infty(ib)=0$ and $\Delta h_\infty=R^2h_\infty$.

The functions $h(a_j+z)/h(a_j)$ are zero-free on the connected tube
$|\operatorname{Im}z|<r_*$. Their nonzero limit is zero-free there as
well. This is Hurwitz's theorem in several variables; it also follows
directly by restricting to a complex line through a proposed zero and
applying the one-variable theorem on a small disk. Lemma~\ref{lem:nearestzero}
now makes the zero at $ib$ simple.
\end{proof}

\begin{corollary}[A simple zero for the original transform]
\label{cor:simplezero}
The Laplace transform of every non-point probability law on a sphere
has at least one simple complex zero.
\end{corollary}

\begin{proof}
Use the sequence of transforms $h_j(z)=h(a_j+z)/h(a_j)$ and the simple
zero $z_*$ of $h_\infty$ from Lemma~\ref{lem:esscherzero}. Choose
$v\in\C^d$ with $dh_\infty(z_*)v\ne0$. On a sufficiently small disk,
the function $s\mapsto h_\infty(z_*+sv)$ has exactly one zero counted
with multiplicity. Rouch\'e's theorem gives the same count for
$s\mapsto h_j(z_*+sv)$ when $j$ is large. Its unique zero is simple,
so $h_j$ has nonzero differential there. Real translation and division
by the positive number $h(a_j)$ preserve that property. Thus $h$ has
a simple zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:powers}]
Translate the sphere to have center zero. Translation multiplies Laplace
transforms and their powers by zero-free exponential factors and changes
neither set of admissible exponents.

Let $t\in\Lambda_{\mathrm{loc}}(\nu)$ and write $M=h^t$ near zero.
Lemma~\ref{lem:localentire} makes $M$ entire and gives $M=h^t$ on
$\R^d$.
The logarithmic derivative identity extends from a neighborhood of the
real space to the entire identities
\[
 h\,\partial_jM=tM\,\partial_jh,\qquad j=1,\ldots,d.
\]
By Corollary~\ref{cor:simplezero}, $h$ has a simple zero. Near that
point, take $s=h$ as one local holomorphic coordinate. The preceding
identities give $s\partial_sM=tM$. Expand $M$ in powers of $s$.
Each nonzero coefficient has an integer index equal to $t$. There is at
least one nonzero coefficient, since $M$ is not identically zero.
Thus $t$ is a positive integer. The converse follows by convolution.

If $P=\nu^{*N}$, a local power $M_P^t$ is $h^{Nt}$, so it is a
probability moment-generating function exactly when $Nt$ is a positive
integer. This proves \eqref{eq:rootspectrum}. Uniqueness follows from
Laplace uniqueness. An identical $q$-fold root exists exactly when
$N/q$ is a positive integer, so the largest such $q$ is $N$.
\end{proof}

\begin{remark}
The proof does not require a sphere-supported law to be convolution
indecomposable. For example, independent symmetric variables on two
orthogonal two-point sets can have a sum supported on a sphere. Theorem
\ref{thm:powers} determines repeated identical powers, including powers
larger than one which are not integers. In particular, it does not infer
positivity of an entire or distributional root from a power identity.
\end{remark}

\section{Classification by total variance}\label{sec:classification}

We include the positive elliptic representation to make the proof
self-contained. It is also the representation used for the affine-trace
classification in \cite{ErcanBass}.

\begin{lemma}[Positive solutions of a constant-coefficient elliptic equation]
\label{lem:positiveharmonic}
Let $R>0$. Every positive $C^2$ solution of
$\Delta u=R^2u$ on $\R^d$, normalized by $u(0)=1$, has a unique
representation
\begin{equation}\label{eq:positiverepresentation}
 u(z)=\int_{|\xi|=R}e^{\xi\cdot z}\,\eta(d\xi)
\end{equation}
by a probability measure $\eta$ on the sphere.
\end{lemma}

\begin{proof}
Let $\mathcal H$ be the convex set of nonnegative entire solutions with
value one at zero. The Harnack inequality and interior elliptic estimates
make $\mathcal H$ compact in the topology of uniform convergence with
all derivatives on compact sets. Its members are strictly positive by
the strong maximum principle.

If $u$ is an extreme point of $\mathcal H$ and $a\in\R^d$, the
translation-invariant Harnack inequality gives
\[
 u(x+a)\le C_a u(x)\qquad(x\in\R^d)
\]
with a constant depending only on $a,R,d$. Choose $C_a>u(a)$.
The decomposition
\[
 u(x)=C_a^{-1}u(x+a)
      +\bigl[u(x)-C_a^{-1}u(x+a)\bigr]
\]
is a decomposition into nonnegative solutions. After normalizing their
values at zero, extremality gives $u(x+a)=u(a)u(x)$. A continuous
positive multiplicative function on the additive group $\R^d$ has the
form $u(x)=e^{\xi\cdot x}$. The differential equation gives $|\xi|=R$.

The Krein--Milman theorem now approximates every member of $\mathcal H$
by finite convex combinations of these exponentials. Compactness of the
sphere gives a weakly convergent subsequence of the corresponding
probability measures, which yields \eqref{eq:positiverepresentation}.
Uniqueness follows from uniqueness of Laplace transforms of compactly
supported measures.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemma~\ref{lem:compact} makes $P$ compactly supported. Thus $M$ is
entire, $K=\log M$ is real analytic on $\R^d$, and
\eqref{eq:maintrace} holds throughout $\R^d$ by analytic continuation.
Put $h=e^{\alpha K}$. A direct calculation gives
\begin{align}
 \Delta h
 &=\alpha h\Delta K+\alpha^2h|\nabla K|^2\notag\\
 &=\alpha c h+\beta\cdot\nabla h.\label{eq:colehopf}
\end{align}
Set $a=\beta/2$ and $u(z)=e^{-a\cdot z}h(z)$. Then
\[
 \Delta u=R^2u,
 \qquad R^2=\alpha c+\frac{|\beta|^2}{4}.
\]
The radius is positive. Indeed, $\tr V(\theta)>0$ for a non-point
law, and \eqref{eq:maintrace} implies
$c+|\beta|^2/(4\alpha)>0$.
Lemma~\ref{lem:positiveharmonic} represents $h$ as the Laplace
transform of a probability measure $\nu$ supported on
\[
 |x-a|^2=R^2.
\]
This law is not a point mass, since otherwise $M=h^{1/\alpha}$ would
have an affine logarithm. As $M=h^{1/\alpha}$ is a probability
moment-generating function, Theorem~\ref{thm:powers} gives
$1/\alpha=N\in\N$. Laplace uniqueness gives $P=\nu^{*N}$ and
uniqueness of $\nu$.

Conversely let $\nu$ be supported on a sphere with center $a$ and
radius $R$. Under each tilt,
\[
 \tr V_\nu=R^2-|m_\nu-a|^2.
\]
For $P=\nu^{*N}$, one has $m=Nm_\nu$ and $V=NV_\nu$. Therefore
\begin{equation}\label{eq:conversetrace}
 \tr V=N(R^2-|a|^2)+2a\cdot m-\frac1N|m|^2,
\end{equation}
which is \eqref{eq:maintrace} with the parameters in
\eqref{eq:classification}.
\end{proof}

\begin{example}[A nonuniform spherical factor]\label{ex:threepoints}
Let $\nu$ give masses $1/2,1/3,1/6$ to
$(2,0),(1,1),(1,-1)$, respectively. Its support lies on
$|x-(1,0)|=1$. For every $N\ge1$, the law $\nu^{*N}$ has
\[
 \tr V(m)=2m_1-\frac1N|m|^2,
 \qquad\Lambda(\nu^{*N})=N^{-1}\N.
\]
For $N=2$, its mean is $(3,1/3)$ and its total variance is $13/9$.
Figure~\ref{fig:convolution} shows its six distinct atoms. Replacing
the three-point law by any probability measure on the same circle
preserves the displayed trace formula.
\end{example}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=.95cm,y=.95cm,>=Latex,font=\small]
 \begin{scope}[shift={(-3.65,0)}]
  \draw[Blue,thick] (0,0) circle (1.3);
  \draw[->,gray] (-1.65,0)--(1.65,0);
  \draw[->,gray] (0,-1.6)--(0,1.6);
  \fill[Teal] (1.3,0) circle (3.8pt);
  \fill[Teal] (0,1.3) circle (3.1pt);
  \fill[Teal] (0,-1.3) circle (2.6pt);
  \node[right] at (1.35,0) {$\frac12$};
  \node[above] at (0,1.33) {$\frac13$};
  \node[below] at (0,-1.33) {$\frac16$};
  \node[below,align=center] at (0,-2.05) {$\nu$ on $|x-(1,0)|=1$\\$\Lambda(\nu)=\N$};
 \end{scope}
 \draw[->,very thick,Ink] (-1.65,0)--(-.4,0)
   node[midway,above] {$*\,\nu$};
 \begin{scope}[shift={(2.25,0)},scale=.7]
  \draw[Blue,dashed] (0,0) circle (2);
  \draw[->,gray] (-2.4,0)--(2.5,0);
  \draw[->,gray] (0,-2.4)--(0,2.4);
  \fill[Coral] (2,0) circle (4pt);
  \fill[Coral] (1,1) circle (4.5pt);
  \fill[Coral] (1,-1) circle (3.4pt);
  \fill[Coral] (0,2) circle (2.9pt);
  \fill[Coral] (0,0) circle (2.9pt);
  \fill[Coral] (0,-2) circle (2.1pt);
  \node[right] at (2.08,0) {$\frac14$};
  \node[above right] at (1.03,1.03) {$\frac13$};
  \node[below right] at (1.03,-1.03) {$\frac16$};
  \node[above] at (0,2.05) {$\frac19$};
  \node[below left] at (-.06,-.06) {$\frac19$};
  \node[below] at (0,-2.05) {$\frac1{36}$};
 \end{scope}
 \node[below,align=center] at (2.25,-2.05)
  {$\nu^{*2}$ inside $|x-(2,0)|\le2$\\$\Lambda(\nu^{*2})=\frac12\N$};
\end{tikzpicture}
\caption{Exact convolution in Example~\ref{ex:threepoints}. The second
law has atoms in the interior of its supporting ball as well as on its
boundary. Its total variance still determines the integer order of its
unique spherical factor. Labels give exact probabilities.}
\label{fig:convolution}
\end{figure}

\begin{example}[Continuous angular distributions]
Take any positive continuous density on $S^{d-1}$, with no symmetry
assumption, and let $\nu$ be the corresponding law. For $P=\nu^{*N}$,
\[
 \tr V(m)=N-\frac1N|m|^2.
\]
The arbitrary density determines the individual covariance entries and
the higher cumulants. The total variance formula is common to all of
them. The exact divisibility spectrum remains $N^{-1}\N$.
\end{example}

\section{Conditional regressions and positive quadratic forms}
\label{sec:regression}

\begin{proof}[Proof of Theorem~\ref{thm:regression}]
Lemma~\ref{lem:compact} makes the law of $Y$ compactly supported.
The conditional identity is preserved by a common Esscher tilt of the
sample, because the change-of-measure density is a function of the
sample mean. Taking expectations under that tilt gives
\[
 \tr V=c_0+\beta_0\cdot m-a\left(|m|^2+\frac1n\tr V\right).
\]
Thus
\[
 \tr V=\frac{c_0}{1+a/n}+\frac{\beta_0}{1+a/n}\cdot m
      -\frac{a}{1+a/n}|m|^2.
\]
Theorem~\ref{thm:main} gives $a/(1+a/n)=1/N$, which is equivalent to
\eqref{eq:regressiongrid}, and gives the spherical representation.
Conversely, \eqref{eq:derivedregression} with $\alpha=1/N$ applies
for every $n\ge2$.
\end{proof}

The regression determines the integer $N$ through
$N=1/a+1/n$. It also determines the center and radius of the spherical
factor through \eqref{eq:coefficientconversion}. The factor itself is
recovered from the positive real $N$th root of the original
moment-generating function.

\begin{corollary}[Positive quadratic forms and ellipsoids]
\label{cor:ellipsoid}
Let $Q$ be positive definite. Suppose a non-point probability law with
a moment-generating function near zero satisfies
\begin{equation}\label{eq:Qtrace}
 \tr(QV(m))=c+\beta\cdot m-\alpha m^{\mathsf T}Qm,
 \qquad\alpha>0.
\end{equation}
Then $\alpha=1/N$ for a positive integer $N$, and the law is the
$N$-fold convolution of a unique probability measure on the ellipsoid
\begin{equation}\label{eq:ellipsoid}
 \left(x-\tfrac12Q^{-1}\beta\right)^{\mathsf T}
 Q\left(x-\tfrac12Q^{-1}\beta\right)
 =\frac cN+\frac14\beta^{\mathsf T}Q^{-1}\beta.
\end{equation}
Every non-point probability law on a positive definite ellipsoid has
local and global J\o rgensen sets equal to $\N$.

For $Y\in L^2$, replace $S_n^2$ by
\[
 S_{n,Q}^2=\frac1{n-1}\sum_i
 (Y_i-\overline Y_n)^{\mathsf T}Q(Y_i-\overline Y_n)
\]
and replace the squared norm in \eqref{eq:regression} by
$\overline Y_n^{\mathsf T}Q\overline Y_n$.
The resulting regression has the same admissible coefficients
$a=n/(nN-1)$ and the corresponding ellipsoidal convolution representation.
\end{corollary}

\begin{proof}
Apply the preceding theorems to $Q^{1/2}Y$. Its covariance trace is
$\tr(QV)$, its mean is $Q^{1/2}m$, and its linear coefficient is
$Q^{-1/2}\beta$. Transforming the resulting sphere back gives
\eqref{eq:ellipsoid}. Invertible linear maps commute with convolution
and preserve the set of admissible powers.
\end{proof}

\section{The affine-trace limit and autonomous Bass laws}\label{sec:closure}

The quadratic coefficient $1/N$ provides a direct limit from finite
spherical convolutions to the affine-trace laws of \cite{ErcanBass}.
We state the limit in the second Wasserstein distance, so both weak
convergence and convergence of second moments are included.

For $b\in\R^d$, write
\[
 S_b=\{\theta:|\theta|^2=2b\cdot\theta\}.
\]
The affine-trace classification in \cite{ErcanBass} gives the cumulant
\begin{equation}\label{eq:affineLK}
 K(z)=\ell\cdot z+\tfrac12z^{\mathsf T}Az+
 \int_{S_b\setminus\{0\}}
 (e^{\theta\cdot z}-1-\theta\cdot z)\tau(d\theta),
\end{equation}
where $A\succeq0$, $Ab=0$ and $\int|\theta|^2\tau(d\theta)<\infty$.
The corresponding trace is $k+2b\cdot m$, with
\begin{equation}\label{eq:affineconstant}
 k=\tr A+\int|\theta|^2\tau(d\theta)-2b\cdot\ell.
\end{equation}
These are the cumulants whose mean maps give autonomous Bass diffusion
coefficients. The spectral measure may have infinite activity.

\begin{lemma}[The affine-trace representation]\label{lem:affinetrace}
Let $P$ have a moment-generating function near zero and cumulant $K$.
If
\begin{equation}\label{eq:local-affine}
 \Delta K=k+2b\cdot\nabla K
\end{equation}
on a neighborhood of zero, then its natural domain is all of $\R^d$
and $K$ has the representation \eqref{eq:affineLK}. Conversely that
representation defines an infinitely divisible probability law with
all real exponential moments and satisfying \eqref{eq:local-affine}.
\end{lemma}

The following proof of the affine case, established in \cite{ErcanBass},
is included to keep the closure classification self-contained.

\begin{proof}
The tilting calculation of Lemma~\ref{lem:regressionidentity}, now
with zero quadratic coefficient, gives for any fixed $n\ge2$
\begin{equation}\label{eq:affine-regression-local}
 \E[S_n^2\mid\overline Y_n]=k+2b\cdot\overline Y_n.
\end{equation}
Uniqueness of the local Laplace transform justifies the conditional
identity exactly as in that lemma. The identity is preserved by any
probability Esscher tilt having a finite second moment.

We first record why a square-integrable law satisfying
\eqref{eq:affine-regression-local} has local exponential moments.
Let $\varphi(t)=\E e^{it\cdot Y}$ and choose a local $C^2$ logarithm
$g=\log\varphi$ near zero. Differentiating the characteristic
function of the sample sum gives
\[
 \E[S_n^2e^{it\cdot\sum Y_j}]=-\varphi(t)^n\Delta g(t),
 \qquad
 \E[\overline Y_n e^{it\cdot\sum Y_j}]
       =-i\varphi(t)^n\nabla g(t).
\]
Consequently $(\Delta-2ib\cdot\nabla)g=-k$.
For $b\ne0$, subtract
$g_p(t)=k\,b\cdot t/(2i|b|^2)$ and set
$h=e^{-ib\cdot t}(g-g_p)$. Then
$(\Delta+|b|^2)h=0$, so $e^{|b|s}h(t)$ is harmonic in $(t,s)$.
Its real and imaginary parts are real analytic by the interior
Poisson formula. When $b=0$, subtracting
$-k|t|^2/(2d)$ makes $g$ harmonic directly. Thus $\varphi$ is real
analytic near zero in either case.

For each coordinate $Y_r$, analyticity gives
$|\partial_r^{2q}\varphi(0)|\le C(2q)!\rho^{-2q}$.
The nonnegative finite difference
$\E(2\sin(tY_r/2))^{2q}$, divided by $t^{2q}$, converges to
$(-1)^q\partial_r^{2q}\varphi(0)$. Fatou's lemma therefore gives
$\E|Y_r|^{2q}\le C(2q)!\rho^{-2q}$.
The power series of $\cosh$ and monotone convergence give
$\E e^{\varepsilon|Y_r|}<\infty$ for small $\varepsilon>0$.
H\"older's inequality over the coordinates gives a nonzero
exponential moment of $|Y|$.

Let $\Theta$ be the interior of the Laplace domain. The preserved
regression gives \eqref{eq:local-affine} throughout $\Theta$.
Suppose $z_*\in\partial\Theta$ is finite and put
$q(t)=\nabla K(tz_*)$, $0\le t<1$. Positivity of the Hessian gives
\[
 |q'(t)|\le |z_*|\tr D^2K(tz_*)
       \le |z_*|\bigl(|k|+2|b||q(t)|\bigr).
\]
Gronwall bounds $q$; integration bounds $K(tz_*)$, and the equation
bounds $\tr D^2K(tz_*)$. Hence
\[
 \sup_{t<1}\E[(1+|Y|^2)e^{tz_*\cdot Y}]<\infty.
\]
Fatou gives a probability boundary tilt at $z_*$ with a finite second
moment. That law retains \eqref{eq:affine-regression-local}, and
the preceding characteristic-function argument supplies local
exponential moments for it. The original Laplace transform is then
finite in a neighborhood of $z_*$, a contradiction. A proper open
convex set containing zero has a finite boundary point; thus
$\Theta=\R^d$.

Put $H=D^2K\succeq0$. Every entry of $H$ solves
$(\Delta-2b\cdot\nabla)H_{ij}=0$. If $b\ne0$, gauge a positive
solution by $e^{-b\cdot z}$ and use
Lemma~\ref{lem:positiveharmonic} with radius $|b|$. This represents
every nonnegative solution as a positive mixture of $e^{\theta\cdot z}$
on $S_b$. For $b=0$, the nonnegative harmonic Liouville theorem gives
the same assertion on $S_b=\{0\}$. Apply this representation to
$u^{\mathsf T}H u$ and use polarization and Laplace uniqueness.
The result is a finite positive semidefinite matrix measure $M$ with
\[
 H(z)=\int_{S_b}e^{\theta\cdot z}M(d\theta).
\]
For precision, positivity of $u^{\mathsf T}M u$ first follows for
all rational $u$ from uniqueness, and then for every real $u$ by
density. Write $M=C\lambda$, where $\lambda=\tr M$ and
$C\succeq0$, $\tr C=1$ almost everywhere.

The Hessian compatibility identities
$\partial_kH_{ij}=\partial_jH_{ik}$ imply
$\theta_kC_{ij}=\theta_jC_{ik}$ by Laplace uniqueness. At nonzero
$\theta$ they force every row of $C$ to be parallel to $\theta$;
symmetry and trace one give
$C=\theta\theta^{\mathsf T}/|\theta|^2$.
Consequently
\[
 H(z)=A+\int_{S_b\setminus\{0\}}
        e^{\theta\cdot z}\theta\theta^{\mathsf T}\tau(d\theta),
 \quad A=M(\{0\}),\quad
 \tau=|\theta|^{-2}\lambda\big|_{\theta\ne0}.
\]
The second spectral moment is finite. Integrating twice, using
$K(0)=0$ and $\nabla K(0)=\ell$, gives \eqref{eq:affineLK}.
All differentiated compensated integrands are locally dominated by
a constant times $|\theta|^2$. Substitution into the differentiated
equation $\Delta\nabla K=2D^2K b$ cancels the integral terms and
gives $Ab=0$. Evaluation at zero gives \eqref{eq:affineconstant}.

Conversely \eqref{eq:affineLK} is a L\'evy--Khintchine cumulant.
Its bounded spectral support gives all real exponential moments,
and differentiation gives \eqref{eq:local-affine}. The data
$\ell,A,\tau$ are unique by uniqueness of the spectral measures
or of the L\'evy--Khintchine triplet.
\end{proof}

\begin{theorem}[Exact closure at zero quadratic coefficient]
\label{thm:closure}
Every non-point law with cumulant \eqref{eq:affineLK} is a limit in
$W_2$ of laws $P_N$ satisfying
\begin{equation}\label{eq:arraytrace}
 \tr V_N(m)=c_N+\beta_N\cdot m-\frac1N|m|^2,
 \qquad c_N\longrightarrow k,\quad\beta_N\longrightarrow2b.
\end{equation}
Each $P_N$ is an $N$-fold convolution of a compactly supported spherical
law and has mean exactly $\ell$.

Conversely, suppose $P_j\to P$ in $W_2$, $P$ has full affine span,
and each $P_j$ is an $N_j$-fold convolution of a sphere-supported law,
where $N_j\to\infty$. Then the coefficients $c_j,\beta_j$ in its
trace identity converge to uniquely determined limits $k,2b$, and $P$
has the representation \eqref{eq:affineLK}. In particular, within the
class of laws with full affine span, the $W_2$ limit class is exactly
the affine-trace class. No convergence assumption on the sphere centers,
the sphere radii or the trace coefficients is required.
\end{theorem}

\begin{proof}[Construction when $b\ne0$]
Put $e=b/|b|$ and diagonalize $A$ on $b^\perp$:
$A=\sum_{r=1}^{d-1}a_ru_ru_r^{\mathsf T}$, where $a_r\ge0$ and
the $u_r$ are orthonormal and perpendicular to $b$.
For $0<\varepsilon<|b|$, define
\[
 s_\varepsilon=|b|-\sqrt{|b|^2-\varepsilon^2},\qquad
 \theta_{r,\pm}=s_\varepsilon e\pm\varepsilon u_r.
\]
These points lie on $S_b$. The finite measure
\begin{equation}\label{eq:smalljumpmeasure}
 \gamma_\varepsilon=
 \sum_r\frac{a_r}{2\varepsilon^2}
   (\delta_{\theta_{r,+}}+\delta_{\theta_{r,-}})
\end{equation}
satisfies
\begin{align*}
 \int\theta\theta^{\mathsf T}\gamma_\varepsilon(d\theta)
 &=A+\frac{s_\varepsilon^2}{\varepsilon^2}(\tr A)ee^{\mathsf T}
 \longrightarrow A,\\
 \int(e^{\theta\cdot z}-1-\theta\cdot z)
       \gamma_\varepsilon(d\theta)
 &\longrightarrow\tfrac12z^{\mathsf T}Az
\end{align*}
uniformly on compact subsets of $\C^d$. The second assertion follows
from the Taylor remainder, since the maximum jump size tends to zero
and the second-moment matrices remain bounded.

Choose $\varepsilon_N\downarrow0$ sufficiently slowly and choose finite
restrictions $\tau_N\uparrow\tau$ sufficiently slowly that the measure
\[
 \sigma_N=\tau_N+\gamma_{\varepsilon_N},\qquad
 L_N=\sigma_N(\R^d),
\]
has $L_N=o(\sqrt N)$. This is possible because each restriction and
each $\gamma_\varepsilon$ has finite mass. For large $N$, define
\begin{equation}\label{eq:triangulararray}
 \nu_N=(1-L_N/N)\delta_0+\frac1N\sigma_N,
 \quad B_N=\int\theta\,\sigma_N(d\theta),
 \quad\delta_N=\ell-B_N,
 \quad P_N=\delta_{\delta_N}*\nu_N^{*N}.
\end{equation}
All of $\nu_N$ is supported on $S_b$, including its atom at zero.
The law $P_N$ has mean $\ell$. If
$F_N(z)=\int(e^{\theta\cdot z}-1)\sigma_N(d\theta)$, its cumulant is
\begin{equation}\label{eq:arraycumulant}
 K_N(z)=\delta_N\cdot z+N\log(1+F_N(z)/N).
\end{equation}
On each compact complex set, $|F_N(z)|\le C L_N$, because $S_b$ is
bounded. Thus the logarithmic remainder is $O(L_N^2/N)=o(1)$, and
\[
 K_N(z)=\ell\cdot z+
 \int(e^{\theta\cdot z}-1-\theta\cdot z)\sigma_N(d\theta)+o(1)
 \longrightarrow K(z).
\]
Here the compensated integrand is bounded by a compact-set constant
times $|\theta|^2$, so the truncated L\'evy integrals converge.
The characteristic functions converge, and hence $P_N$ converges weakly.

The exact covariance is
\[
 \Cov(P_N)=\int\theta\theta^{\mathsf T}\sigma_N(d\theta)
                      -\frac1N B_NB_N^{\mathsf T}.
\]
Since $|B_N|\le2|b|L_N$, the second term tends to zero. The first
term converges to $A+\int\theta\theta^{\mathsf T}\tau(d\theta)$.
Together with the fixed mean, this proves $W_2$ convergence.

The law $P_N$ is the $N$-fold convolution of the translate of $\nu_N$
by $\delta_N/N$. This factor lies on a sphere with center
$b+\delta_N/N$ and radius $|b|$. Equation~\eqref{eq:conversetrace}
therefore gives
\[
 \beta_N=2b+2\delta_N/N,\qquad
 c_N=-2b\cdot\delta_N-|\delta_N|^2/N.
\]
The coefficients converge as asserted, because
$2b\cdot B_N=\int|\theta|^2\sigma_N(d\theta)$ and
$|\delta_N|^2/N\to0$.
\end{proof}

\begin{proof}[Construction when $b=0$]
In this case $S_b=\{0\}$, so \eqref{eq:affineLK} is Gaussian.
Let $A=\sum_ra_ru_ru_r^{\mathsf T}$ and $q=\tr A>0$.
Let $\nu_N$ give mass $a_r/(2q)$ to each point
$\pm\sqrt{q/N}\,u_r$. Then $\nu_N$ is supported on a sphere centered
at zero, has mean zero and covariance $A/N$. The centered triangular
array satisfies the Lindeberg condition because its maximum jump size
tends to zero. Thus $P_N=\delta_\ell*\nu_N^{*N}$ converges in $W_2$
to $N(\ell,A)$. Its exact trace coefficients are
$\beta_N=2\ell/N$ and $c_N=q-|\ell|^2/N$, as required.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
 \begin{scope}[shift={(-3.15,0)}]
  \draw[Blue,thick] (1.35,0) circle (1.35);
  \draw[->,gray] (-.55,0)--(3.05,0) node[right] {$b$};
  \draw[->,gray] (0,-1.75)--(0,1.75) node[above] {$b^\perp$};
  \fill[Ink] (0,0) circle (2pt);
  \node[below left] at (0,0) {$0$};
  \fill[Ink] (1.35,0) circle (1.8pt);
  \draw[Teal,thick] (.2626,-.8)--(.2626,.8);
  \fill[Teal] (.2626,.8) circle (3pt);
  \fill[Teal] (.2626,-.8) circle (3pt);
  \draw[Coral,thick] (.0606,-.4)--(.0606,.4);
  \fill[Coral] (.0606,.4) circle (2.6pt);
  \fill[Coral] (.0606,-.4) circle (2.6pt);
  \node[above right,Teal] at (.3,.8) {$\theta_{\varepsilon,+}$};
  \node[below right,Teal] at (.3,-.8) {$\theta_{\varepsilon,-}$};
  \node[Blue] at (2.37,1.32) {$S_b$};
 \end{scope}
 \node[align=left,text width=5.3cm] at (3.03,.5) {
  $M_N=N\theta\theta^{\mathsf T}\nu_N$\\[6pt]
  $M_N\ \rightharpoonup\ A\delta_0+\theta\theta^{\mathsf T}\tau$\\[9pt]
  $2M b=\theta\,\tr M$\\[5pt]
  At $\theta=0$: $A b=0$.};
 \node[align=center] at (0,-2.12)
 {$\displaystyle\theta_{\varepsilon,\pm}
   =\bigl(|b|-\sqrt{|b|^2-\varepsilon^2}\bigr)\frac b{|b|}
       \pm\varepsilon u,\qquad u\perp b.$};
\end{tikzpicture}
\caption{Gaussian covariance arises from pairs of small jumps tangent
to the spectral sphere at the origin. Their normal displacement is of
order $\varepsilon^2$, while their tangential displacement is of order
$\varepsilon$. The matrix-measure identity also proves the converse:
every Gaussian covariance appearing in a limit annihilates $b$.
The drawing shows one normal--tangent plane.}
\label{fig:gaussianlimit}
\end{figure}

\begin{proof}[Converse]
We first obtain the coefficients directly from the convergent laws.
Fix a sample size $n\ge2$, write $X_j=\overline Y_{n,j}$, and let
$T_j=S_{n,j}^2$. Lemma~\ref{lem:regressionidentity} gives
\begin{equation}\label{eq:closure-regression}
 \E[T_j\mid X_j]
 =\frac{c_j+\beta_j\cdot X_j-N_j^{-1}|X_j|^2}
        {1-(nN_j)^{-1}}.
\end{equation}
Couple the samples with coordinatewise $L^2$ convergence. Then
$X_j\to X$ in $L^2$ and $T_j\to T$ in $L^1$.
Since $P$ has full affine span, the law of $X$ has full affine span.
Choose $d+1$ bounded continuous nonnegative functions $h_0,\ldots,h_d$
such that the matrix
\[
 B=\bigl(\E[h_r(X)(1,X^{\mathsf T})]\bigr)_{r=0}^d
\]
is invertible. Such functions can be supported on small neighborhoods
of $d+1$ affinely independent points of $\supp\Law(X)$.
Each neighborhood has positive mass, and its normalized row can be
made arbitrarily close to the corresponding point $(1,x^{\mathsf T})$.

Multiply \eqref{eq:closure-regression} by $h_r(X_j)$ and take
expectations. This gives a linear system
\[
 B_j\begin{pmatrix}c_j\\\beta_j\end{pmatrix}=v_j,
 \quad
 (v_j)_r=(1-(nN_j)^{-1})\E[h_r(X_j)T_j]
                +N_j^{-1}\E[h_r(X_j)|X_j|^2].
\]
The matrices $B_j$ converge to $B$, and the vectors $v_j$ converge.
These assertions follow from $L^2$ convergence of $X_j$, $L^1$
convergence of $T_j$, and bounded continuity of the $h_r$.
Consequently $(c_j,\beta_j)\to(k,2b)$ for uniquely determined limits.
The covariance of $P_j$ is positive definite for all sufficiently large
$j$, so its trace coefficients are also unique there.

We now identify the limiting law without any exponential-moment
assumption on $P$. Write $P_j=\nu_j^{*N_j}$ and let $\Theta_j$ have
law $\nu_j$. By the sphere trace formula,
\begin{equation}\label{eq:factor-sphere}
 |\Theta_j|^2=\beta_j\cdot\Theta_j+c_j/N_j
 \quad\hbox{almost surely}.
\end{equation}
The supports of all sufficiently late $\nu_j$ lie in one compact ball.
If $\ell_j=\E_{P_j}Y$, then
\[
 N_j\E\Theta_j=\ell_j\longrightarrow\ell,
 \qquad
 N_j\E|\Theta_j|^2
 =\tr\Cov(P_j)+|\ell_j|^2/N_j
\]
is bounded. Define finite positive semidefinite matrix measures
\begin{equation}\label{eq:matrixmeasures}
 M_j(d\theta)=N_j\theta\theta^{\mathsf T}\nu_j(d\theta).
\end{equation}
Pass to a weakly convergent subsequence with limit $M$.
Equation~\eqref{eq:factor-sphere} implies that $M$ is supported on
$S_b$. Moreover, as vector measures,
\begin{equation}\label{eq:matrixconstraint}
 M_j\beta_j=\theta\,\tr M_j-c_j\theta\nu_j.
\end{equation}
The last term tends to zero in total variation, since $c_j$ is bounded
and $\E|\Theta_j|\to0$. Therefore
$2Mb=\theta\,\tr M$. At the origin this gives $Ab=0$, where
$A:=M(\{0\})\succeq0$.

Off the origin the rank-one direction of \eqref{eq:matrixmeasures}
passes to the limit. More precisely, on every compact set avoiding
zero,
$M(d\theta)=\theta\theta^{\mathsf T}|\theta|^{-2}\tr M(d\theta)$.
Thus
\begin{equation}\label{eq:matrixdecomposition}
 M=A\delta_0+\theta\theta^{\mathsf T}\tau(d\theta),
 \qquad
 \tau(d\theta)=|\theta|^{-2}\tr M(d\theta)\quad(\theta\ne0),
\end{equation}
and $\int|\theta|^2\tau(d\theta)<\infty$.

To identify the characteristic function, fix $\xi\in\R^d$ and put
$p_j=\E e^{i\xi\cdot\Theta_j}$. The preceding moment bounds give
$p_j-1=O(N_j^{-1})$. The logarithm near one therefore satisfies
$N_j\log p_j=N_j(p_j-1)+o(1)$. Taylor's formula in integral form gives
the exact identity
\begin{align}
 N_j(p_j-1)
 &=i\xi\cdot\ell_j
   -\int_0^1(1-s)
       \int e^{is\xi\cdot\theta}\,
              \xi^{\mathsf T}M_j(d\theta)\xi\,ds.\label{eq:charlimit}
\end{align}
Weak convergence of the finite matrix measures passes this expression
to its limit. Using \eqref{eq:matrixdecomposition}, that limit is
\[
 i\xi\cdot\ell-\tfrac12\xi^{\mathsf T}A\xi
 +\int_{S_b\setminus\{0\}}
     (e^{i\xi\cdot\theta}-1-i\xi\cdot\theta)\tau(d\theta).
\]
This is the L\'evy--Khintchine exponent of the weak limit $P$.
The bounded spectral support and finite second spectral moment make
the compensated integral entire, and yield \eqref{eq:affineLK}.
Its trace is $k'+2b\cdot m$, where $k'$ is the right side of
\eqref{eq:affineconstant}. Taking limits in the trace identity at
zero shows $k'=k$. Uniqueness of the L\'evy--Khintchine triplet
identifies every subsequential matrix-measure limit, so the full
sequence converges to \eqref{eq:matrixdecomposition}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:completeclosure}]
First, every $W_2$ limit of convolution powers with orders tending to
infinity is infinitely divisible. To see this directly, write
$P_j=\nu_j^{*N_j}$ and fix an integer $q\ge2$. Split the $N_j$
summands into $q$ blocks of $k_j=\lfloor N_j/q\rfloor$ terms and a
remainder of fewer than $q$ terms. If $\Theta_j\sim\nu_j$, then
\[
 \E\Theta_j=\frac{\E_{P_j}Y}{N_j},\qquad
 \Cov(\Theta_j)=\frac{\Cov(P_j)}{N_j}.
\]
The block laws $Q_j=\nu_j^{*k_j}$ have uniformly bounded second
moments, so they are tight. The remainder tends to zero in $L^2$.
Along a subsequence $Q_j\Rightarrow Q$, independence and convergence
of characteristic functions give $P=Q^{*q}$. Since this holds for
every $q$, $P$ is infinitely divisible. If $P$ has full affine span,
Theorem~\ref{thm:closure} identifies its affine-trace representation
and proves the converse in that case. For condition \textup{(i)},
Lemma~\ref{lem:affinetrace} supplies the spectral representation
\eqref{eq:affineLK} used by that theorem.

It remains to construct every infinitely divisible limit in a proper
affine subspace. An isometry and a translation reduce the problem to
an infinitely divisible law $P\in\cP_2(\R^m)$ embedded as
$P\otimes\delta_0$ in $\R^{m+1}$, with $m<d$; unused coordinates
can then be set to zero. A point mass is obtained from symmetric
two-point sums with variance tending to zero, followed by translation.
We may therefore assume $P$ is not a point mass.

Write its characteristic exponent in the finite-second-moment
L\'evy--Khintchine form \cite{Sato}
\begin{equation}\label{eq:generalLK}
 \Psi(\xi)=i\ell\cdot\xi-\tfrac12\xi^{\mathsf T}A\xi
 +\int_{\R^m\setminus\{0\}}
     (e^{i\xi\cdot x}-1-i\xi\cdot x)\tau(dx),
 \qquad \int|x|^2\tau(dx)<\infty.
\end{equation}
Choose finite compactly supported measures $\sigma_N$ on
$\R^m\setminus\{0\}$ such that
\begin{align}
 \int(e^{i\xi\cdot x}-1-i\xi\cdot x)\sigma_N(dx)
 &\longrightarrow\Psi(\xi)-i\ell\cdot\xi,\label{eq:spectralapprox}\\
 \int xx^{\mathsf T}\sigma_N(dx)
 &\longrightarrow A+\int xx^{\mathsf T}\tau(dx),\notag
\end{align}
and $L_N:=\sigma_N(\R^m)=o(\sqrt N)$.
For an explicit choice, truncate $\tau$ to
$1/r\le|x|\le r$ and approximate each eigenvector component
$a_u u u^{\mathsf T}$ of $A$ by masses $a_u/(2\varepsilon^2)$ at
$\pm\varepsilon u$. Let $r\to\infty$ and $\varepsilon\downarrow0$
sufficiently slowly as $N\to\infty$. Taylor's formula and the finite
second spectral moment prove \eqref{eq:spectralapprox}.

Let $D_N\ge1$ bound $|x|$ on $\supp\sigma_N$, and choose
$R_N\to\infty$ with $D_N/R_N\to0$ and $R_N>2D_N$.
Lift each point to
\begin{equation}\label{eq:largespherelift}
 T_N(x)=\bigl(x,r_N(x)\bigr),\qquad
 r_N(x)=R_N-\sqrt{R_N^2-|x|^2}.
\end{equation}
The image lies on the sphere in $\R^{m+1}$ with center
$R_Ne_{m+1}$ and radius $R_N$, and
\begin{equation}\label{eq:verticalbound}
 0\le r_N(x)\le\frac{|x|^2}{R_N},\qquad
 \int r_N(x)^2\sigma_N(dx)
 \le\frac{D_N^2}{R_N^2}\int|x|^2\sigma_N(dx)\longrightarrow0.
\end{equation}
Define
\[
 \widehat\nu_N=(1-L_N/N)\delta_0
                  +N^{-1}(T_N)_\#\sigma_N,
 \quad
 d_N=(\ell,0)-\int T_N(x)\sigma_N(dx),
 \quad
 P_N=\delta_{d_N}*\widehat\nu_N^{*N}.
\]
For all sufficiently large $N$ these are probability laws. The law
$P_N$ has mean $(\ell,0)$ and is an $N$-fold convolution of the
spherical law obtained by translating $\widehat\nu_N$ by $d_N/N$.

Its projection onto the first $m$ coordinates has exponent
\[
 i\xi\cdot(\ell-B_N)
    +N\log\left(1+\frac1N
          \int(e^{i\xi\cdot x}-1)\sigma_N(dx)\right),
 \qquad B_N=\int x\sigma_N(dx).
\]
The logarithmic error is $O(L_N^2/N)=o(1)$, so
\eqref{eq:spectralapprox} gives convergence of this projection to $P$.
Its covariance is
$\int xx^{\mathsf T}\sigma_N(dx)-B_NB_N^{\mathsf T}/N$.
Since $|B_N|^2\le L_N\int|x|^2\sigma_N(dx)$, this covariance
converges to that of $P$. The horizontal convergence is therefore in
$W_2$. The last coordinate has mean zero, and its variance is at
most the left integral in \eqref{eq:verticalbound}, which tends to
zero. Hence $P_N\to P\otimes\delta_0$ in $W_2$.

The construction preserves the mean and works for every sufficiently
large integer $N$. Any finitely many missing terms may be filled with
spherical convolution laws of the same mean. This proves the complete
closure statement.
\end{proof}

\end{document}